\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[The optimal stagger for $6h+1$ sides]{The optimal stagger and minimum hulls\\ of animals of regular $(6h+1)$-gons}
\newcommand{\area}{\operatorname{area}}
\newcommand{\vv}{\mathbf u}
\begin{abstract}
We determine the limiting minimum hull area per cell
for each sufficiently large $k\equiv1\pmod6$. It is the
area per centre in an array of alternating rows whose
relative translation solves two linear equations. The
same coefficient holds for paths without additional
contacts. Allowing incidental boundary contacts, the
error has order the square root of the number of cells.
The exact shift requires order $k^2$ whole-side steps
between neighbouring rows.
To prove the lower bound we show that equality
in a first-order inequality on sectors forces parallel
rows in the local triangular lattice. We then compare
the two halves of a Voronoi cell separately with those
at the optimal translation. In this way an error that
would otherwise be quadratic in the angular mesh is
confined to neighbourhoods of strict inequalities.
\end{abstract}
\maketitle

\section{Introduction}
Fix $k=6h+1$. Let $H_k(n)$ denote the minimum hull area
of $n$ regular $k$-gons with apothem one half, disjoint
interiors and a connected graph of whole-side contacts.
For $H_k^p(n)$ require a path of such contacts with
nonconsecutive cells disjoint, boundaries included. We
consider the minimum problem of \cite[II.10 and
II.11(6)]{K}. For the conventions see \cite{KK}. In
units of cell area divide our values by $(k/4)\tan t$,
where
\[
 t=\pi/k,\quad D=\sqrt3/2,\quad c=\cos(t/2),\quad
 s=\sin(t/2),\qquad g=(1+\sec t)/2.
\]
Put $\vv_\theta=(\cos\theta,\sin\theta)$ and
\[
    \alpha=2\pi/3-t/6,\qquad \beta=\pi/3-5t/6 .
\]
Define $X,Y$ by the nonsingular system
\begin{equation}\label{system}
 \vv_\alpha\cdot(X-c,Y)=g,\qquad
 \vv_\beta\cdot(X,Y-s)=1.
\end{equation}

\begin{theorem}\label{main}
For sufficiently large $k\equiv1\pmod6$, with $d=\varphi(k)/2$,
\[
 cYn+a\sqrt n-C\le H_k(n)\le H_k^p(n)
                        \le cYn+C_k n^{1/2+1/(2d)}
\]
for absolute $a>0,C$. For the ordinary minimum,
\[
                  H_k(n)\le cYn+O(k^2\sqrt n).
\]
Thus for each such fixed $k$ the excess above $cYn$
has order $\sqrt n$. Moreover for every fixed integer
$m\ge1$ the upper bound $cYn+O_m(\sqrt n+nt^m)$ holds
uniformly in $n$ as $k\to\infty$ in this residue class.
\end{theorem}

In particular, the first correction $t/4$ obtained in
\cite{F} is followed by a negative quadratic correction.
Expansion in \eqref{system} gives
\begin{equation}\label{first}
 \begin{gathered}X=1/2+Dt/2+O(t^2),\quad
 Y=D+t/4+25Dt^2/216+O(t^3),\\
 cY=D+t/4-Dt^2/108+O(t^3).\end{gathered}
\end{equation}
For example to find the quadratic term of $Y$, add the
equations at that order. The second-order contributions
of $X$ cancel and one obtains $2D[t^2]Y=25/144$.
We do not give a numerical threshold in $k$ or a
classification for finite $n$.

\section{The comparison array}
Use type $A$ with side normals at $t/2+2t\mathbb Z$ and
type $B$ with the opposite normals. A row consists of
\[
            (2ic,0)\text{ of type }A,\qquad
            ((2i+1)c,s)\text{ of type }B
                      \qquad(i\in\mathbb Z).
\]
Consecutive cells along it share whole sides. Translate
the row by multiples of $(x-c,y)$ with
$x=1/2+Dt/2+o(t)$ and $y=D+t/4+o(t)$. There are three
kinds of vectors to nearby centres in the row above:
\[
        (x,y+s),\qquad (x-c,y),\qquad (x,y-s).
\]
The first goes from a low to a high centre and has length
$1+Dt+o(t)$, greater than two circumradii. The second
joins like types. The third goes from a high to a low
centre. All other interrow distances exceed two circumradii
by a fixed margin.

The difference body for like types is a regular $2k$-gon
of apothem $g$, with facet normals on both normal grids.
For opposite types it is twice the polygon at the starting
centre. The directions of the last two vectors above are
$2\pi/3-t/2+o(t)$ and $\pi/3-t/2+o(t)$. Their respective
normal offsets from $\alpha,\beta$ are $-t/3+o(t)$ and
$t/3+o(t)$. Since $\alpha=t/2+4ht$ and
$\beta=-t/2+2ht$, these are indeed the facets met by
the rays. Thus nonoverlap is equivalent to
\begin{equation}\label{cone}
          \vv_\alpha\cdot(x-X,y-Y)\ge0,\qquad
          \vv_\beta\cdot(x-X,y-Y)\ge0 .
\end{equation}
This also proves that $(X,Y)$ gives a packing with
area per centre $cY$. Strict inequalities remove the
additional contacts.

\section{The first-order inequality with its slack}
We recall the estimates of \cite{F,S} and retain the
amounts left after the transfers. Assume $n\ge2$ and
choose a spanning tree of the whole-side contacts.
The two types alternate along every edge. Put $R=1/\sqrt3$.
At each centre $z$ intersect its Voronoi cell with the
disk of radius $R$ about $z$. The area is $D+\delta_z$
with $\delta_z\ge0$. By the cap lemma of \cite{S},
with at most a bounded number of exceptions at least
$D+\min(\delta_z,c_0)$ of that area lies in the hull of
the centres enlarged by a disk of radius $1/2$, where
$c_0>0$ is absolute. For small deficit there are six
neighbours at distances $1+O(\delta_z)$ and successive
angles $\pi/3+O(\delta_z)$, including every unit neighbour.
In this case we use the full Voronoi cell. It lies inside
the centre hull, since its radius is $R+O(\delta_z)$
and the neighbours enclose a disk of radius $D-O(\delta_z)$.
No further bisectors intervene by unit separation.

Call a centre good if $\delta_z\le100t$. Write $b$ for
the number of bad centres. Use as sector centres those
with no bad centre within distance two, including themselves.
At most $25b$ centres are omitted by packing disks of
radius $1/2$. For good pairs at distance below $2R$ set
\[
                  w_e=\sqrt3(|e|-1)/t .
\]
These are bounded nonnegative weights. Each sector centre
has six incident rays in cyclic order, all to good centres,
forming a fan of six near-equilateral triangles. All
outer edges have weights too. The tree edges have weight
zero. Between consecutive tree rays consider the sector
of $m$ triangles, allowing a complete turn for a leaf.
Write $I$ for the sum on the $m-1$ internal rays and $W$
for the sum on the outer edges. The sector angle is $2pt$
for an integer $p$. With $j=p-mh$ one has
\begin{equation}\label{sector}
         I-W=m/2-3j+O(t),\qquad \sum_{\rm sectors}j=1
\end{equation}
at each sector centre. Indeed the triangle angle on
radial weights $u,v$ with opposite weight $w$ is
$\pi/3+(2w-u-v)t/3+O(t^2)$ by the cosine law.

Assign to each end of a weighted edge half its weight.
The demand at a sector is $3(1-j)/4$. If $m=2,j=0$
and the internal weight is below $3/2$, transfer $1/4$
from the other end of the internal edge to this centre.
Let $\tau_z$ be the net incoming amount. The transfer
can only come from a ray separated from both bounding
tree edges by at least one further ray on each side.
Indeed if either adjacent edge at the donor were a tree
edge, two contacts at a common neighbour would make an
angle $2pt$ near $\pi/3$. Their opposite edge would have
weight $3(p-h)-1/2+O(t)$, at least $5/2-O(t)$ by
nonnegativity. This is the edge requesting the transfer,
a contradiction.

Write $r$ for the number of outgoing transfers in a sector
and $G$ for its incoming amount. Its slack is
\[
             \sigma=I/2+G-r/4-3(1-j)/4 .
\]
Every slack is at least $-O(t)$. In fact $m=1$ forces
$j\ge1$. If $j\ge1$ each donor pays from its own half
weight, at least $1/2-O(t)$ by \eqref{sector} at the
requesting end. For $m\ge3,j\le0$ we have
\begin{equation}\label{large}
       \sigma=W/2+(m-3-r)/4-3j/4+O(t),
                    \qquad r\le m-3.
\end{equation}
For $m=2,j\le0$ use $I\ge1-3j-O(t)$ and the transfer
rule. These estimates also show that a good omitted
centre has nonnegative remaining half weights.

\section{What vanishing slack forces}
We give a local argument by passage to a limit. Consider
disks of radii tending to infinity about chosen centres,
with $t\to0$, all vertices in the disks sector centres
and the slacks tending uniformly to zero. On each fixed
disk the limiting arrangement is the triangular lattice
after a rotation and translation. Indeed the six unit
neighbours at one point force the same grid at the next,
and two centres tending to the same position must coincide
by unit separation. Induction supplies the entire lattice
and its covering radius excludes any additional points.
Pass diagonally to fixed tree incidences, transfer decisions
and sector integers, and to limiting weights. The integers
are bounded by \eqref{sector}. All statements about
equalities in the next lemma refer to this labelled limit.

\begin{lemma}\label{tight}
The only possible degrees are one and two. At degree
two there is a sector of three triangles with $j=0$
and one with $j=1$. The former has internal weights
$0,3/2$ in some order, and the latter has two zero
internal weights. There are no transfers.
\end{lemma}
\begin{proof}
Call $j\le0$ active. For $j\ge1$ equality requires
$j=1$, $I=0$ and no outgoing transfers, since a donor
retains at least $1/4$ on its ray. For active $m\ge3$,
\eqref{large} forces $j=0,W=0,r=m-3$. For active $m=2$
the only possibilities are
\[
       j=0,\quad (I,G)=(1,1/4)\quad\text{or}\quad(3/2,0).
\]
Indeed a negative $j$ already gives strict excess, and
the other alternatives follow by setting the slack to
zero. In the second alternative the other end cannot
be next to a tree ray by the same two-contact argument
as for a request. It is therefore an internal ray away
from the ends of a sector of at least four triangles.
That sector must be active because the weight is positive.
But every such interior position must donate by $r=m-3$,
contrary to $G=0$. Thus every active sector has $W=0$.

Two positive edges cannot meet in a single triangle.
Otherwise at the remote end of one such edge it is an
internal ray of an active sector with a positive outer
edge. This rules out active sectors of five or more
triangles, since they must donate on consecutive internal
rays. For four triangles the middle internal ray must
donate, so has weight one by the two-triangle calculation
at its other end. Its neighbours are zero, contradicting
$I=2$. Now no donations are possible, excluding active
two-triangle sectors as well. An active sector of three
triangles has $I=3/2$ and just one positive ray.

Any one-triangle sector has $j=1$ and its outer weight
would be $5/2$. No positive internal ray can have that
weight. We have exactly one inactive sector by
\eqref{sector}, and each other sector takes three
triangles. This proves the lemma.
\end{proof}

\begin{lemma}\label{parallel}
If the limiting lattice also has no leaves, the tree
edges are parallel rows in lattice coordinates. On each
row the active side alternates. Between two adjacent rows
the positive edges match every second vertex of one row
to every second vertex of the other with a common offset.
\end{lemma}
\begin{proof}
The tree edges at each vertex are opposite in lattice
coordinates, hence continue in both directions indefinitely.
Nonparallel lattice lines of these three families intersect
at a lattice point, so all the lines are parallel.
Call a vertex facing a particular gap if its active
sector lies in that gap. Each facing vertex is incident
with one positive edge across the gap, whose other end
must face it too. The two opposite vertices of the
triangles on this edge face away, since the positive
edge is an outer edge there. Each vertex facing away
has exactly one such positive outer edge in the gap,
as $W=3/2$ in its inactive sector.

Index the two rows by $A_i,B_i$ so $A_i$ sees
$B_{i-1},B_i$ across the gap. If $A_iB_i$ is positive
then $A_{i+1}$ and $B_{i-1}$ face away. Also $A_{i-1}$
must face away: otherwise it must match $B_{i-2}$ and
$B_{i-1}$ would see two positive outer edges. Reflection
handles the other offset. Thus no adjacent pair faces
the same gap. Applying this on both sides of every row
forces alternation. The facing vertices now have fixed
parities on the two rows, determining the matching.
\end{proof}

\begin{figure}
\centering
\begin{tikzpicture}[scale=1.34]
\foreach \i in {0,...,5}{
  \pgfmathsetmacro{\bot}{.10*mod(\i,2)}
  \pgfmathsetmacro{\top}{1.14-.10*mod(\i,2)}
  \coordinate (A\i) at (\i,\bot);
  \coordinate (B\i) at (\i+.56,\top);
}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5}{
 \draw[very thick] (A\i)--(A\j) (B\i)--(B\j);
 \draw[gray,dashed] (B\i)--(A\j);
}
\foreach \i in {0,2,4}{\draw[blue!80!black,very thick] (A\i)--(B\i);}
\foreach \i in {1,3,5}{\draw[gray,dashed] (A\i)--(B\i);}
\foreach \i in {0,...,5}{
 \fill (A\i) circle(.035) node[below] {$A_{\i}$};
 \fill (B\i) circle(.035) node[above] {$B_{\i}$};
}
\end{tikzpicture}
\caption{A gap with the turns exaggerated. Heavy horizontal
chains are tree edges. Blue edges have limiting weight
$3/2$ and dashed edges have limiting weight zero.
The subscripts index positions, independently of cell type.}
\end{figure}

\section{Exact comparison in a regular neighbourhood}
We explain how the labelled limit determines actual geometry
for small positive $t$. In the configurations giving
Lemma~\ref{parallel}, on any fixed patch the active sector
angle is exactly $6ht=\pi-t$, and its opposite is $\pi+t$.
Thus each row follows alternating steps at angles $\pm t/2$
relative to its mean direction. Normalize a lower row
horizontally and choose a facing vertex at the origin
whose positive edge runs up to the right, reflecting
when necessary. Its rightward tree edge has angle $t/2$.
Write $F$ for the opposite end of the positive edge.
By the angle calculation in \eqref{sector}, the angle
from the rightward tree edge to $F$ is
$\pi/3-t/2+o(t)$, since the adjacent outer weight tends
to zero and the radial weights to $0,3/2$. Hence the
direction of $F$ is $\pi/3+o(t)$. At $F$ the angle from
the leftward tree edge to the reverse positive ray is
also $\pi/3-t/2+o(t)$. The leftward edge therefore has
direction $\pi+t/2+o(t)$. In fact it is exactly $\pi+t/2$,
since the two normal grids together have spacing $t$.

Consequently the rows are translates with the types
specified in the comparison array. Since
$|F|=1+Dt+o(t)$, writing $F=(x,y+s)$ gives precisely
$x=1/2+Dt/2+o(t)$ and $y=D+t/4+o(t)$. This argument
applies at every gap, possibly with a reflection. The
two sides of a row need not have the same translation.

\begin{lemma}\label{fans}
In these patches each full Voronoi cell has area at
least $cY$ for all sufficiently late members of the
sequence.
\end{lemma}
\begin{proof}
For one gap let $F_+(x,y,t)$ be the sum of the Voronoi
portions in the three triangles of a facing sector, and
$F_-(x,y,t)$ the corresponding sum in an away sector.
The functions are independent of the side of the gap:
the half-turn interchanging the two rows interchanges
low and high cells and preserves the staggered centres.
Reflection handles the other choice of matching.
Only the two adjacent rows enter each sum.

At $(x,y,t)=(1/2,D,0)$ both gradients in $x,y$ equal
$(0,1/2)$. To verify this, in a triangle with incident
lengths $a,b$ and corresponding opposite angles $A,B$
the Voronoi portion is $(a^2\cot A+b^2\cot B)/8$.
Its differential at the equilateral triangle is
$(da+db)/(4\sqrt3)+d\gamma/6$, where $\gamma$ is
the angle at the centre. In the fan the angle sum
is fixed when $x,y$ vary. The two internal lengths
have gradients $(1/2,D),(-1/2,D)$ in some order and
each occurs twice. This gives the assertion.

Both functions are smooth near the stated point since
the triangles remain acute. By \eqref{cone},
$y-Y\ge0$ and $|x-X|\le(5/2)(y-Y)$ for small $t$,
using $\cos\alpha<-2/5$, $\cos\beta>2/5$. Along
the segment from $(X,Y)$ to $(x,y)$ both functions have
horizontal derivative of magnitude at most $1/40$
and vertical derivative at least $1/5$. Hence neither
decreases. The two reference values sum to $cY$.
Indeed in the periodic comparison array at $(X,Y)$
each centre has one fan of each kind, and a period
parallelogram of area $2cY$ contains two centres.
The full Voronoi cell is the sum of its two fans,
proving the lemma even for different translations on
its two sides.
\end{proof}

\section{Summing without a quadratic error}
The limiting argument has two uniform consequences.
There exist a fixed radius $L$, $\eta>0$ and a threshold
in $k$ with the following properties. If every centre
within $L$ is a sector centre with total slack below
$\eta$, the central degree is at most two. If, moreover,
there are no leaves within $L$, the central degree is
two, the central transfer is zero and the full Voronoi
area is at least $cY$. Otherwise we could choose radii
tending to infinity, slack thresholds tending to zero
and $k$ tending to infinity, contradicting
Lemmas~\ref{tight}--\ref{fans}. Total slack tending to
zero suffices because each individual slack is bounded
below by $-O(t)$.

Let $q$ be the number of sector centres with total slack
at least $\eta$. The first consequence bounds the number
of branch vertices by $O(b+q)$ by unit separation. The
number of leaves is then $O(1+b+q)$ by the tree degree
sum. Hence the second consequence applies outside a set
of $O(1+b+q)$ centres. The constants here are fixed and
may depend on $L,\eta$.

To sum the estimates, use the full Voronoi area $V_z$
at good centres and the part of the truncated area within
$P+\tfrac12 B$ at bad centres, with $P$ the hull of the
centres and $B$ the unit disk. Put
\[
            V'_z=V_z+\frac t3\left(\tau_z-
                                  \tfrac34(d_z-2)\right),
\]
where $d_z$ is the tree degree. The sums of $V'_z$ and
$V_z$ differ by $t/2$, since transfers cancel.
For a sector centre the fan differential about the
equilateral configuration, summed over the full circle,
gives
\[
 V_z=D+\frac t6\sum_{e\ni z}w_e+O(t^2),\qquad
 V'_z=cY+\frac t3\sum_{\text{sectors at }z}\sigma+O(t^2).
\]
Here we used \eqref{first} and that demands sum to
$3(d_z-1)/4$. Thus we have at least $cY-O(t^2)$,
with an additional $\eta t/3$ at the $q$ centres. At
centres covered by the second uniform consequence use
$V'_z\ge cY$ directly.

At good omitted centres the same differential can be
used with all six distances, dropping nonnegative
contributions from bad neighbours. The remaining half
weights after donations are nonnegative. Thus we have
$V'_z\ge cY-5t/4-O(t^2)$ by $d_z\le6$. At bad centres
there is no transfer and the cap estimate gives the same
bound with an additional $100t$, apart from a bounded
total loss. Summing, and using $100>25\cdot5/4$, gives
\[
 \sum_z V_z\ge cYn+60tb+\eta tq/3-O((1+b+q)t^2)-O(1).
\]
The quadratic errors are absorbed for small $t$.

For the positive boundary term, let $b'$ count the bad
centres whose disks of radius $R$ extend outside $P$.
Their deficits are bounded below by an absolute constant,
since a near-regular hexagon of neighbours encloses that
disk. Thus the preceding sum gains a further absolute
positive multiple of $b'$ up to bounded error. Also
at least $\max(0,p/2-\pi R^2b')$ of the outer strip
is uncounted, where $p$ is the perimeter of $P$ counted
twice on a segment. Together these terms give a positive
multiple of $p$ up to bounded error. The disjoint
inscribed disks imply $p\ge\sqrt n-1$. This proves the
lower bound of Theorem~\ref{main}.

\section{Strict connections}
We give details of the upper bound because the strict
inequalities in \eqref{cone} require two independent
adjustments. The construction adapts the descending
legs of \cite{T}. A legal step from type $A$ has complex
direction $v\omega^j$, and from $B$ the negative of such
a direction, where $v=\exp(\mathrm i t/2)$ and
$\omega=\exp(2\mathrm i t)$.

\begin{lemma}\label{motions}
Two paths with equal numbers of steps from type $A$,
ending at type $A$, can be arranged to have displacement
difference within $O_k(Q^{1-d})$ of any target of norm
at most two, with lengths $O_k(Q)$ for integers $Q\ge2$.
Their horizontal deviations from their respective initial
points are bounded absolutely. Each path goes down in
blocks of four steps, with isolated changes as specified
below. For every fixed $m$ the error may instead be made
$O_m(t^{m+1})$ with $O_m(1)$ steps as $t\to0$.
\end{lemma}
\begin{proof}
One type has the downward vertical among its normals,
the other has choices at offsets $\pm t$. In a standard
block use both offsets once at that type and the vertical
twice at the other. In a modified block one position on
each path may be replaced by different legal directions
within $\pi/2+2t$ of downward. Keep at least two standard
blocks between modifications and at both ends.

Every difference $v(\omega^{j+1}-\omega^j)$ or its negative
can be realized by one such modification. Choose the
type for which the midpoint direction of the two steps
is in the closed downward semicircle and choose the
order. Therefore any element of $v(1-\omega)\mathbb Z[\omega]$
written with integer coefficients of total absolute
value $B_0$ in the generators can be realized with
$O(1+B_0)$ blocks. For bounded resulting displacement
we can order the horizontal differences greedily, each
time choosing the sign opposite the current sum when
available. The partial sums then stay bounded by the
larger of two and the final absolute value. Restore the
horizontal average after each pair of modifications by
identical steps on the two paths, replacing a vertical
step at a tilt near $30^\circ$ on the appropriate side.
Each correction has horizontal size between $0.4$ and
$0.6$, so a bounded number suffice. This preserves the
difference and bounds the horizontal deviations.

Write $\xi=\omega+\omega^{-1}$. The real field has
degree $d$. Any bounded real number can be approximated
within $O_k(Q^{1-d})$ by a polynomial in $\xi$ of degree
below $d$ with integer coefficients of size $O_k(Q)$.
Indeed the $(Q+1)^d$ distinct values with coefficients
from zero to $Q$ lie in an interval of length $O_k(Q)$.
A nonzero difference $\lambda$ is $O_k(Q^{1-d})$ with
all conjugates $O_k(Q)$. In the real embeddings round
the coordinates of the vector with the target in the
first component and zeros elsewhere in the basis
$\lambda,\lambda\xi,\ldots,\lambda\xi^{d-1}$. The
errors are $O_k(Q^{1-d})$ in the first component and
$O_k(Q)$ elsewhere. Inverting the fixed embedding
matrix of the power basis proves the assertion, as
in \cite{E}. Apply this to the two real coordinates
in the basis $v(1-\omega),v(1-\omega)\omega$ of the
complex plane. Expanding the powers of $\xi$ proves
the first claim.

For the uniform version use directions in an open arc
of width $\pi/2$ about the downward vertical. Signed
differences of boundedly many such unit vectors fill
any prescribed bounded disk, by the inverse function
theorem at two nonparallel directions and subtraction
of two copies of an open disk in the image. Round to
legal directions at one fixed type to get error $O(t)$.
For $j=1,\ldots,m$ divide the current residual of order
$t^j$ by $(\omega-1)^j$ and perform the same approximation
on the bounded quotient. Multiply the result back by
$(\omega-1)^j$ using the binomial expansion. The sum
of its coefficients is zero so the directions can be
paired as differences at the same type. All rotations
remain in the permitted arc of modifications for small
$t$. This improves the error to $O_m(t^{j+1})$ using
boundedly many blocks, as required.
\end{proof}

\subsection*{An exact translation when boundary contacts are allowed}
The two equations in \eqref{system} happen to give a
translation in the difference module itself. The
horizontal coordinate of the translation from one low
cell to the next low cell is $X-c$, not the horizontal
coordinate $X$ of the neighbouring high cell. Put
\[
 R=\mathbb Z[\omega],\quad
 u=\omega^{3h}=-e^{-\mathrm i t},\quad U=u+u^{-1},
 \qquad r=(X-c+\mathrm i Y)/v .
\]
Then $U=-2\cos t$ is a unit of $R$. Indeed $u^2$
has odd order $k$ and the inverse of $1+u^2$ is
the negative sum of the odd powers of $u^2$ with
exponents between one and $k-2$. Multiply by $u$
to obtain $U^{-1}$.

\begin{lemma}\label{exact}
The displacement $vr$ is a sum of $O(k^2)$ signed
differences $v(\omega^i-\omega^j)$.
\end{lemma}
\begin{proof}
Write
\[
 a=e^{\mathrm i\alpha}/v=\omega^{2h},\quad
 b=e^{\mathrm i\beta}/v=-\omega^{-2h-1},\quad
 z=e^{-\mathrm i t}=-u .
\]
The two projected vectors divided by $v$ are $r$ and
$r+z$. Doubling the projections and multiplying them
by $a,b$ respectively gives
\begin{align*}
 r+a^2\bar r &= a(1-2/U)=-a(1-u)(1-u^{-1})/U,\\
 r+b^2\bar r &=2b-z-b^2/z=-(b-z)^2/z.
\end{align*}
Put $w=b^2/a^2=\omega^{-(2h+1)}$. Since
$3(2h+1)-k=2$ and $k$ is odd, $w$ generates the
same cyclic group as $\omega$. Each right side
contains two factors divisible by $1-w$ in $R$.
Subtracting the equations and dividing by
$a^2(1-w)$ therefore gives $\bar r\in(1-w)R$.
The first equation gives the same conclusion for $r$.

For the count, write each of $1-u,1-u^{-1},b-z$
as $1-w$ times a signed sum of at most $k$ powers,
using the geometric series. In the subtraction divide
only one of the two factors in each term. The other
factor remains a difference of powers. The expansion
of $U^{-1}$ has at most $k$ terms. Thus $\bar r$ is
a sum of $O(k^2)$ differences of powers and conjugation
gives the claim.
\end{proof}

Each difference costs at most two modified blocks.
If both steps lie in the same closed semicircle cut
out by the horizontal line, choose the downward sign
and the order giving the desired difference. Otherwise
split the difference through a direction $v\omega^j$
within $t$ of the horizontal. This intermediate choice
is allowed with either sign. The width argument in
Lemma~\ref{motions} still applies, since horizontal
differences have magnitude at most two and the final
displacement is bounded.

\begin{corollary}\label{cost}
The fewest whole-side steps between low cells on
successive rows of the exact array, allowing any
horizontal period and cells outside the array in the
connecting walk, has order $k^2$.
\end{corollary}
\begin{proof}
For the upper bound use the two descending legs and
the fixed connecting row described below. For the
lower bound divide all steps by $v$. Every step is a
signed power of $\omega$, so its modulus remains one
under every cyclotomic automorphism. The required
displacement is $r+m(1-u)$ for some integer $m$ since
$2c/v=1-u$.

Use the automorphism $\sigma$ raising $\omega$ to the
power $(k+3)/2$, coprime to $k$. It commutes with
conjugation. Then
\[
 \sigma(a)=u,\quad \sigma(w)=\omega^{-1},\qquad
 \sigma(u)=(-1)^{(k+3)/2}e^{-\mathrm i(\pi/2+3t/2)} .
\]
In particular $|\sigma(U)|=2\sin(3t/2)$.
In the subtraction in Lemma~\ref{exact} the first
right side now has modulus asymptotic to $2/(3t)$
and tends in direction to the real axis. The second
has modulus at most four. The divisor
$u^2(1-\omega^{-1})$ is asymptotic to $2\mathrm i t$.
Thus $|\sigma(r)|\sim 1/(3t^2)$ and its direction
approaches the imaginary axis up to sign. The line
through $1-\sigma(u)$ makes limiting acute angle
$\pi/4$ with this axis. Projecting perpendicular to
that line gives a lower bound
$(1+o(1))/(3\sqrt2\,t^2)$ on the number of steps,
uniform in $m$.
\end{proof}

\subsection*{Joining the rows}
Take $J=\lceil\sqrt n\rceil$, $L=\lceil n/(2J)\rceil$
and $J$ rows of $2L+2$ centres, each extending to the
left from a low right endpoint through alternating high
and low cells. Their right endpoints are the first $J$
multiples starting at zero of
\[
                      (2Mc+x-c,y),
\]
where $M$ is a sufficiently large absolute integer.
In Lemma~\ref{motions} target $(X-c,Y+C_k' Q^{1-d})$
with $C_k'$ larger than four times the error constant.
For sufficiently large $Q$ the resulting difference
$(x-c,y)$ gives strict inequalities in \eqref{cone} and
is as close to $(X,Y)$ as needed. In the uniform version
target $(X-c,Y+10t^{m+1})$ and use the lemma with $m+1$.
In applying the facet test for fixed $k$, use the open
neighbourhood of $(X,Y)$ in which the same facets apply.
For the ordinary minimum use $(x,y)=(X,Y)$ exactly
by Lemma~\ref{exact}.

At alternate pairs of right endpoints extend by the
rightward step at $t/2$ and then by 39 nearly vertical
descending steps with alternating choices of ties.
The ends have type $A$. Append the paths in
Lemma~\ref{motions}, the first at the lower row and the
second at the upper. Their bottoms are now separated by
$(2Mc,0)$. Join by $M$ pairs of steps at $t/2,-t/2$.
At the remaining pairs use the half-turned construction
at the left ends, reversing the row indices. The half-turn
about the midpoint between the first right and last left
endpoints preserves the set of rows and interchanges
the two types.

We check the clearances. Include the first rightward
extension in the row test. The next point is nearly
one unit below it and at distance tending to $\sqrt2$
from the original endpoint. All subsequent points are
farther below. The higher rows lie at least $1+D-o(1)$
above this next point. Earlier rows end far to the left
by the horizontal increment. The two legs of a connection
and the legs of successive connections on the same side
are horizontally separated by the choice of $M$. Within
the legs two successive steps have resultant length at
least $\sqrt{2-2\sin(3t)}$, and any three successive steps
after the first descend by at least $2\cos t-\sin(2t)$.
The bottom path stays within $s$ of its horizontal line.
The last steps on each leg are standard, giving distance
$\sqrt2-O(t)$ across the turns, and from two steps along
the bottom path the horizontal separation from the near
bottom is at least $2c$. Points two or more steps above
the bottom are separated by height. The buffer blocks
ensure the same clearance even when an isolated step
has a small upward component. Thus all these comparisons
have fixed strict margins above $\sec t$.

If the legs have length at most $F=o(\sqrt n)$, the
parallel lines of opposite endpoints have separation
of order $\sqrt n$ since $M$ is fixed. Hence opposite
connections cannot meet. The rows alone contain at least
$n$ cells. Truncate the resulting path at $n$ cells.
The enclosing parallelogram of base $2Lc$ and height
$(J-1)y$ has perimeter $O(\sqrt n)$, and enlargement
by $O(1+F)$ covers all cells. The area is therefore at
most $cyn+O((1+F)\sqrt n)$. Take $Q=\lceil n^{1/(2d)}\rceil$
for fixed $k$. For the uniform version $F=O_m(1)$;
one row handles bounded sizes by increasing the constant.
For the exact translation $F=O(k^2)$, use the construction
when $n\ge C_0 k^4$ for a sufficiently large absolute
$C_0$. The legs then have length at most a sufficiently
small constant times $\sqrt n$ for the same separation
and area estimates. Below that threshold one row costs
$O(n)=O(k^2\sqrt n)$. This finishes the proof.

\section{Verification scope}
The file \texttt{Item21Fan.lean} verifies the scalar
equality conditions for the sectors, the isolated positive
edge implication, the facet system algebra, the gradient
comparison and the final absorption inequality.

The file \texttt{Item21ExactRows.lean} proves the
trace inversion and step ideal calculation from the
two complex projection equations and root relations. The local
lattice argument, Voronoi geometry and connected path
construction are written proofs.


\begin{thebibliography}{9}
\bibitem{F} P. Gaur, Sheared rows and the minimum hull area
of regular polygon animals with $6h+1$ sides, manuscript
(2026), Paper 048.
\bibitem{S} P. Gaur, Minimum hulls of odd polygon animals
to second order, manuscript (2026), Paper 046.
\bibitem{T} P. Gaur, The exact leading term for minimum
hulls of odd polygon animals with $3\mid k$, manuscript
(2026), Paper 052.
\bibitem{E} P. Gaur, The leading term for minimum convex
hulls of animals of even regular polygons, manuscript
(2026), Paper 041.
\bibitem{KK} Enumeration of generalized
polyominoes, \href{https://arxiv.org/abs/math/0605144}{arXiv:math/0605144} (2006).
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}